\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sequences that imitate the Kolakoski sequence and what they rule out},
 pdfauthor={Johnny Paglino},pdfsubject={Run lengths, letter frequencies and missing factors}}
\newtheorem{lemma}{Lemma}
\newtheorem*{thA}{Theorem A (computer-assisted)}
\newtheorem*{thB}{Theorem B}
\newtheorem*{thC}{Theorem C}
\newtheorem*{thD}{Theorem D}
\newcommand{\K}{\mathcal K}
\newcommand{\col}{\mathcal C}
\newcommand{\bb}{\{1,2\}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\eps}{\varepsilon}
\numberwithin{equation}{section}
\title[Sequences that imitate the Kolakoski sequence]{Sequences that imitate the Kolakoski sequence\\ and what they rule out}
\author{Johnny Paglino}
\date{January 2027}
\begin{document}
\raggedbottom
\begin{abstract}
Two old questions about the Kolakoski sequence are open. Does the proportion
of $2$'s have a limit? Does every smooth word occur in it? This paper answers
neither. It shows that several natural ways to prove them cannot work.
For this we build sequences that share the properties such a proof would use,
but for which the answer is no.

On the first question, a word on $1,2$ begins like the Kolakoski sequence,
contains no cube and obeys the same expansion rule on whole rows at almost
every height. Yet its proportion of $2$'s has no limit (computer-assisted).
A second sequence, on $9,12,31$, equals its own list of run lengths and never
repeats a parity history, and its mean changes less and less from one
expansion to the next. Yet its mean has no limit.

On the second question, two sequences equal their own lists of run lengths,
and their letter moves connect all states at every finite depth. Yet each
misses a word that its rule allows.

A proof for the Kolakoski sequence must therefore use more than these
properties. A table shows which of fifteen properties each example has.
\end{abstract}
\maketitle

\section{What the examples are for}

The first runs of the Kolakoski sequence are
\[
  \K=1\mid 22\mid 11\mid 2\mid 1\mid 22\mid 1\mid 22\mid 11\mid\cdots .
\]
Reading their lengths gives the same sequence. Two questions about it are
open \cite{Sing,complex}:
\begin{enumerate}
\item Does the proportion of $2$'s have a limit?
\item Does every smooth word occur, that is, every word allowed by the rule?
\end{enumerate}
Many properties of $\K$ are known, and it is natural to try to derive an
answer from some of them. This paper tests such plans. If another sequence has
all the properties that a proof would use, and the answer for it is no, then
the proof cannot work for $\K$ as planned. We give four sequences of this kind.
\begin{itemize}
\item \emph{A plan for the first question:} use the beginning of $\K$, the absence of
cubes, the small number of different factors, and the fact that the rule holds
on almost all whole rows. Theorem A excludes it.
\item \emph{Another plan for the first question:} show that the mean changes less and less
from one expansion to the next, and use that the sequence reads its own run
lengths and never repeats a parity history. Theorem C excludes it.
\item \emph{A plan for the second question:} show that the letter moves connect all
states at every finite depth, and conclude that every allowed word occurs.
Theorems B and D exclude it.
\end{itemize}
Each plan needs a further property of $\K$. Table~\ref{tab} lists fifteen
properties and says which of them each example has, so that other plans can be
checked against it. None of the four sequences has all the properties of $\K$, and
nothing here answers either question about $\K$, in one direction or the other.

\subsection*{Basic notions}

For a word $W=w_0w_1\cdots$ on positive integers, put
\[
 P(x)=\sum_{i<x} w_i,\quad M(x)=P(x)/x\quad(x>0).
\]
A cut $x$ precedes $w_x$. The children of site $x$ occupy the sites
$[P(x),P(x+1))$; $x$ is their parent. A \emph{self-reader} equals the list of the lengths of
its maximal constant runs. In this case the children form run $x$.
Its letter is called its colour. In $\K$ the colour is $1+(x\bmod 2)$.

An expansion replaces each letter $a$ by $a$ copies of the assigned
colour. In the binary case the colours alternate. A finite binary word is
\emph{smooth} if repeated passage to run lengths, deleting singleton
end runs at each step, reaches the empty word without leaving $\bb$.
Equivalently it can occur in alternating expansions of arbitrarily
great depth, with the starting colour free at each step. To see this,
use two-sided words so there is room on either side. The surviving
runs in a factor are complete, so each shortened word is a factor
one level up. Conversely, given the shortened factor, expand it in
the required phase and take one letter from either neighbouring run
where a singleton was deleted. If the shortened factor is empty,
one letter or a transition suffices.

For other colour rules we will exhibit the precise meaning of
\emph{allowed} that we use. A block of parents with neighbours occurs
in the self-reader. Expand it starting at a freely chosen index residue
and take a factor. Its parent block already has ancestry of arbitrary
depth. Thus the witness needs freedom only at the last step.
We use this test for the two omission examples.

\subsection*{Means}
If $P(x)>x$ and $\mu_x$ is the mean on $[x,P(x))$, splitting the prefix gives
\begin{equation}\label{fall}
 M(x)-M(P(x))=(1-1/M(x))(M(x)-\mu_x).
\end{equation}
On $\bb$, $M$ is one plus the proportion of $2$'s. Set $n_0=2$ and
$n_{j+1}=P(n_j)$. Row $j$ consists of the sites $[n_j,n_{j+1})$.
We call $j$ the height of the row.
It is exact if every site in it gives precisely the prescribed children.
A set of heights has uniform density zero if the largest number of
its elements in any $r$ consecutive heights is $o(r)$.

\begin{thA}
For any prescribed finite prefix of $\K$ there is a word on $\bb$
beginning with it, without a cube $uuu$ for $|u|>0$, in which every
ten consecutive sites contain an isolated $2$. All rows are exact
for the binary rule outside a set of heights of uniform density zero.
For some $\eta>0$ and infinitely many $j$,
\[
                 M(n_j)-M(n_{j+1})\ge\eta .
\]
The proportion of parents with incorrect children has positive upper
limit. The word can have polynomial factor complexity. The proof uses a binary code and finite computer checks of the code, of its
joins and of the places where a piece can be cut.
\end{thA}

The next word has no incorrect children at all. Write
\[
 \col_q(x)=(P^i(x)\bmod q)_{i\ge0}
\]
for the column of a cut, starting with digit zero. Write $\col=\col_2$
and $c_i(x)$ for its digits. For binary columns these are the parity histories of
Della Corte \cite[Definition 7]{DC} for initial segments.

\begin{thC}
Let $T(0)=0$ and let every successive difference of $T$ lie in
$[13.8,15.2]$. There is a self-reader on $\{9,12,31\}$ with
$P(x)=T(x)+O(1)$ and all columns $\col(x)$ distinct.
Run $x$ has colour $9$ if $c_0(x)=0$. Otherwise it has colour $12$
or $31$ according as $c_3(x)=0$ or $1$.
One can have $M(P(x))-M(x)\to0$ while the limit points of
$M(n_j)$ form the entire interval $[14,15]$.
\end{thC}

\subsection*{Factors}
Suppose the colour at $x$ is $f(w_x,x\bmod q)$. Crossing a letter
then acts on the first $h$ digits of the column by a permutation.
Transitivity means that one can pass from any such string to any
other by some sequence of letter moves. The sequence of moves may
be chosen freely. The word itself follows a single path.

\begin{thB}
The self-reader with cyclic colours $3,4,2,1$ starting with $3$
has transitive moves on all finite columns modulo $4$. It omits
$21134$, an allowed factor.
\end{thB}

Mark every cut by its column. In a marked square the letters of
the two halves agree and corresponding cuts have the same marks.

\begin{thD}
There is a self-reader with colour determined by the parent letter
and the parity of its index. Its moves are transitive at every binary
depth. It misses an allowed factor. Equal columns recur, but two copies
of a nonempty word of length $w$ starting at equal columns are at
distance greater than $2w$. In particular there is no marked square.
\end{thD}

\subsection*{Earlier results}
Kowalski and P\k{e}kalski \cite[\S\S1,3]{KP} study concatenated
binary inflations. Their convention excludes $000$ and $111$ and
permits longer cubes. Their deterministic rule applies at each step.
Our earlier binary model \cite{model} has sparse errors counted by
sites, density $1/2$ and late parity conflicts. Theorem A counts heights. Its word can also have polynomially many
factors of each length.
A single wrong row may occupy a positive fraction of a prefix.

Boisson, Jamet and Marcovici \cite[\S5]{BJM} use greedy choices in
a directed construction. Akiyama and coauthors \cite{AJ} study two
periodic directions. Our earlier examples include a self-reader
with a measurable parity eigenfunction \cite{control}, a sparse
third colour giving a prescribed constant bias \cite[\S6]{barrier},
and cycles with different limiting means on successive rows
\cite{means}. In C a single word tracks a moving mean.

Omission in a cyclic self-reader is old. See Sing \cite[\S1]{Sing}
and Cassaigne and Henry \cite[Corollary 1.34]{CH} for two letters
of the same parity. Huang \cite[Theorems 4 and 10]{Huang} treats in
particular cyclic self-readers whose $q$ letters are congruent modulo
$q$. A cyclic relabelling preserves the run lengths and changes the
starting phase. Nonclosure under this permutation gives an omission.
In that case all letter moves induce the same translation on the first
two digits, so cannot act transitively there. Shen
\cite[Theorem 2.3]{Shen} proves connectivity for two letters of odd
sum. In B the sum is $10$, even though the action is transitive.
D allows the colour to depend also on the letter. Our earlier
exclusion of marked squares for $\K$ is in \cite{marked}.

We prove the two omission results together, then the drifting example,
and finish with the binary construction. The letters A--D serve as
column headings in Table~\ref{tab}.

\section{Moving the cut}

For $h>0$ the crossing permutation of a letter $a$ is
\begin{equation}\label{move}
 g_a(s,v)=(s+1,g_{f(a,s)}^{\,a}v).
\end{equation}
Here $s$ is taken modulo $q$, the second action has depth $h-1$ and
at depth zero every action is trivial. The formula follows by crossing
$a$ children in the next row. It also defines the action on unused
strings. Induction proves bijectivity. Inverses can be replaced by
positive powers at finite depth.

Let $L_s$ be the group of actions on the tail $v$ obtained by paths
returning the first digit to $s$. If $f(a,s)=f(b,s)=c$, crossing $a$
and then crossing $b$ backwards gives
\begin{equation}\label{section}
                         g_c^{\,a-b}\in L_s .
\end{equation}
If a path from $s$ to $t$ acts on tails by $V$, then
$V^{-1}L_t V\subseteq L_s$, by taking the path and returning.

\begin{lemma}\label{cyclic}
For a cyclic order of $q$ distinct letters containing two consecutive
integers, the moves are transitive at every depth.
\end{lemma}
\begin{proof}
Write $c_s$ for the colour at $s$. The consecutive integers in
\eqref{section} give $g_{c_s}\in L_s$. Starting from $s$, take
$k$ steps with one fixed letter. The tail action is a product of
powers of $g_{c_s},\ldots,g_{c_{s+k-1}}$. If these already belong
to $L_s$, transporting $g_{c_{s+k}}$ back and undoing the conjugation
puts it in $L_s$ too. Thus $L_s$ contains every generator at the
smaller depth. The first digit cycles, so induction proves the claim.
\end{proof}

\subsection*{Proof of Theorem B}
Write $U$ by starting with three copies of $3$, then running through
the given order, with run $i$ of length $U_i$. At every cut $i\ge1$
we have $P(i)>i$, so the length is already available. Lemma~\ref{cyclic}
applies.

We claim $P(i)$ is odd whenever $i$ is odd. The odd letters stand
in $[0,3)$ and in
\[
                 [P(4k+3),P(4k+5)),\qquad k\ge0 .
\]
For $i=1$ the claim holds. At any larger odd $i$, the endpoints of
these later intervals up to $i$ have smaller odd preimages. By
induction they are odd. Count the odd letters before $i$. After
the first three, each complete interval contributes an even number,
as does an unfinished interval cut at $i$. This proves the claim.

Consequently $2\,1^x3^y\,4$, with $x,y>0$, requires $x+y$ even.
But $21$ occurs with neighbours at a transition from $2$ to $1$.
Expand it in colours $1,3$ and take one letter on either side.
This gives the missing $2\,11\,3\,4$.\hfill$\square$

\section{An omission without marked squares}

We give the rule for D. In the next display the entries in each
parenthesis are indexed by parity $0,1$, in that order. Start with
$w_0=2$ and set
\[
\begin{aligned}
 f(2,\cdot)&=(2,1), & f(1,\cdot)&=(45,99),\\
 f(3,\cdot)&=(75,90),& f(5,\cdot)&=(45,54),\\
 f(9,\cdot)&=(33,22),& f(11,\cdot)&=(27,18).
\end{aligned}
\]
Call $3,5$ positive small letters and $9,11$ negative small letters.
The positive large letters $75,90,45,54$ all have rule $(3,5)$.
The negative large letters $33,22,27,18,99$ all have rule $(9,11)$.
Thus the beginning is
\[
            2\,2\mid1\,1\mid45\mid99\mid 3^{45}\mid11^{99}
            \mid75^3\mid90^3\mid75^3\mid\cdots .
\]
Here powers denote repetition, including for multi-digit letters.

Start a band at cut 4 and end it at $P(4)=6$. Successive bands
are its successive images. The first is $45,99$. Large and small
bands alternate. In each, a positive stretch is followed by a negative
stretch. This follows by induction as sign is preserved. Consecutive
parents of one sort give distinct colours by parity, while the
palettes of distinct sorts are disjoint across every boundary that
occurs. The four initial runs also meet correctly. Since the surplus
$P(i)-i$ is positive from $i=1$ on, this defines a self-reader.

\subsection*{The action on all strings}
Use only the twelve small and large letters other than $99$.
They form a closed set under the rule. Every permutation preserving
prefixes of binary strings has order a power of two. Indeed its
square fixes the first bit, and one can induct on the two subtrees.
Thus an odd power generates the same cyclic group.

In \eqref{section} take $(a,b)=(54,45)$ and $(33,22)$.
The differences are odd. We get $g_3,g_9$ in $L_0$ and $g_5,g_{11}$
in $L_1$. For each small $a$ cross $a$ and then undo $45$.
The inverse step contributes the known multiplier $g_{f(45,s)}^{-45}$.
Removing that multiplier leaves $g_{f(a,s)}^a$. As $a$ is odd,
$g_{f(a,s)}$ belongs to $L_s$. Between them the two groups now
contain all twelve generators at the smaller depth. Transport from
digit 0 to digit 1 via $45$. Its tail action $g_3^{45}$ is already in
$L_0$, so $L_0$ contains $L_1$. Induction proves transitivity.

\subsection*{Which columns actually occur}
Starting at level zero in each band, add $11$ on a positive small
letter and $-5$ on a negative small letter. On a large letter multiply
the corresponding step by the letter itself. Let $X(z)$ be the
level at cut $z$. Define
\[
       F(X)=495\floor{X/2},\qquad t_i(X)=F^i(X)\bmod 2 .
\]
All band boundaries are even and have level zero. The level at
$P(z)$ is $X(z)$ for a large band and $F(X(z))$ for a small band.

To check the assertions, start with $45\cdot11-99\cdot5=0$.
A large letter preserves its total step on expansion. The resulting
small band has even length because every step is odd and the total
is zero. Every small letter is odd, so the next band also has even
length. Across a small band, $z$, $P(z)$ and $X(z)$ change parity
together. The products of a positive small letter and its colour are
$225,270$ at the two parities and those of a negative one are
$297,198$. Thus the four image increments divided by $495$ are
$5,6,-3,-2$. These are precisely the changes of $\floor{X/2}$.
This proves the assertions inductively.

It follows that the two forms of the column are
\[
\begin{aligned}
 \text{small band}\quad &(t_0,t_0,t_1,t_1,t_2,t_2,\ldots),\\
 \text{large band}\quad &(z\bmod2,t_0,t_0,t_1,t_1,\ldots),
\end{aligned}
\]
with $t_i=t_i(X(z))$. Two levels agree in their first $i$ digits
exactly when their difference is divisible by $2^i$. Indeed each
common digit divides the difference by two and multiplies it by
the odd number 495. In particular, different levels give different
columns within one sort. The equal levels $440$ at cuts $46$ and $62$
in the first small band give equal columns. So do all band boundaries.

\subsection*{Separation of marked copies}
Let identical factors of length $w>0$ start at cuts $z<z'$ of equal
column. The initial letters $1,2$ can be ignored since their two
occurrences start at opposite parities. The two starts have the same
sort and sign. They cannot be in one stretch, by strict monotonicity
of level. They are therefore at least two bands apart.

A copy cannot contain a positive letter followed by a negative one.
Otherwise the columns at that transition agree by \eqref{move}.
But in successive bands of a given sort the peak levels change from
$X$ to $F(X)>X$, starting at $495$. If the first copy starts positive,
it ends by the peak, and the entire next band, longer than $w$, lies
before the second start. If it starts negative, let $r$ letters remain
in that stretch and let the next band have stretches of lengths $a,b$.
Then $w\le r+a$. The positive stretch one band farther has length at
least $3a$, and $r<a+b$. Thus
\[
                  z'-z\ \ge\ r+a+b+3a\ >\ 2(r+a).
\]
This proves the separation in both cases.

\subsection*{A missing factor}
In a large band after the first, any run of $75$ starts at an even
cut. Indeed its parent is a $3$ at an even cut and small-band cuts
preserve parity under $P$. In the same way any twelve letters wholly
inside such a band determine their starting parity. They contain a
change since the runs have length at most eleven. The new colour
determines the parity at the change.

Consider
\[
                  5\;3^{90}\;5^{75}\;3^{75}\;5 .
\]
The three complete runs would require parents $90,75,75$ with $90$
at an even cut. The $75$ run would begin at an odd cut. The initial
bands have no such factor either. To see legality, take two successive
$3$'s starting at an odd cut inside a long positive small stretch.
Their expansion gives $90^3\,75^3$. Use the last $90$ and first two
$75$'s with a neighbour on either side. The actual start of this
triple is odd. Its actual expansion gives the factor with $3$ and $5$
interchanged. Starting the triple at even parity gives the displayed
factor. This completes the proof of Theorem D.\hfill$\square$

There is no corresponding finite parity test in the small bands.
Let $b$ count possible pairs of letters flanking a cut.
Choose more than $b\,2^{j+1}$ interior cuts in a rising large stretch. Two have the same
neighbours, parity and first $j$ level digits. Their levels differ.
If their first different level digit is $i$, the first different
column bit is $2i+1$. Expanding the two neighbours $2i+1$ times gives
identical words on both sides of cuts of opposite parity, with at
least $3^{2i+1}$ letters on either side.

The means of D also fall infinitely often. At a band start $x$,
\eqref{fall} gives $M(P(x))=1+\mu_x(1-1/M(x))$. A small band gives
at most 12 and a sufficiently late large band at least 13, since
$M(x)\ge3$ eventually.

\section{A self-reader with vanishing changes and no limit}

We prove Theorem C. For this construction only, number both letters
and runs from 1. Write $W_s=w_{s-1}$ and $a_s$ for the colour of run
$s$. Start with nine $9$'s. All odd runs have colour $9$.
Even runs have colour $12$ or $31$, recorded by a bit $b_s=0$ or $1$.
Neighbours always differ. Since $P(s-1)\ge s$ for $s\ge2$, each
length $W_s$ is available in time. Set
\[
 S(r)=\sum_{s=1}^r W_sa_s=P^2(r),\qquad
 R(u)=\{P(u-1)+1,\ldots,P(u)\}.
\]
Use $R(u)$ as a block of \emph{run indices}. It has $W_u$ members
and every run in it has length $a_u$. This is where the fact that
the word reads itself enters the construction.

\subsection*{Recording the colour}
For each odd $u$ we need
\begin{equation}\label{repair}
                   S(P(u))\equiv b_{u+1}\pmod 2 ,
\end{equation}
since the left side is $P^3(u)$ modulo two. Reserve the penultimate
even index of $R(u)$. There are at least four even indices. The
reserved one is at least $9u-3>u+1$. Decide all other choices in the
block first. For $u=1$ this includes the choice of run 2. The length
of the reserved run is 9. Its two possible colours change the left
side by $9\cdot19$, so exactly one choice works. Its own bit will
be recorded farther on. Even $u$ requires no such operation.

\subsection*{Following the target}
At the start of a block, let $r=P(u-1)$. If $S(r)\ge T(P(r))$
use $12$ at every free even index, otherwise use $31$.
Call these choices low and high. The average colour in a normal
block is at most $115/9$ in the low case and at least $150/9$ in
the high case. Indeed for $m=9,12,31$ indices, of which $e$ are even,
the upper and lower totals allowing one adverse change are
\[
                  9m+3e+19,\qquad 9m+22e-19 .
\]
Use $e=\lceil m/2\rceil$ and $\floor{m/2}$ respectively.
The lengths within the block agree, so these estimates apply also to
the mean over the output. The output length is between 81 and 961.
By the slope bounds, the absolute error decreases by at least 81
unless it crosses zero. The change on any part of one block is
bounded by $D=961\cdot17.2$. Thus $|P(x)-T(x)|$ stays bounded,
including inside runs.

\subsection*{Distinguishing every cut}
We add sparse prescriptions. Every $y>0$ can be written uniquely as
$P^a(u)$ with $u$ outside the range of $P$. Indeed $P$ is strictly
increasing and $P(x)\ge9x$. This representation can be found before
run $y$ is chosen, since a positive preimage is at most $y/9$.
For $a\ge10$ require
\begin{equation}\label{squares}
 c_3(y)=1 \quad\Longleftrightarrow\quad
             a+3=(2u+1)m^2\ \text{ for some integer }m\ge1 .
\end{equation}
If $y$ is odd, set $b_{y+1}$ accordingly. If $y$ is even, make
$a_y=31$. Then the runs in $R(y)$ have odd length 31, so an extra
penultimate-even choice in that block sets $c_3(y)$ as required.

If $y=P(k)$ the two possible colour prescriptions are
at the last index of $R(k)$ or the first of $R(k+1)$. Neither can
use a reserved index. One may decide these boundary colours when
planning the block. All required inverse chains are known then,
since a full block has at most 31 indices and the prescriptions
start at $9^{10}$. The blocks affected, including extra parity
repairs, have indices in
\[
                  \bigcup_{k\in P^9(\mathbb N_{>0})}\{k,k+1\}.
\]
Successive $k$'s are at least $9^9$ apart. Even allowing two
successive exceptional blocks, there are more than $2D/81+2$
normal blocks before the next pair. The preceding error estimate
therefore still gives a uniform bound.

For $x=P^a(u)$ the ones in its column, apart from an initial segment,
now occur exactly at indices $i$ with $i+a=(2u+1)m^2$. Their count
through $L$ divided by $\sqrt L$ tends to $(2u+1)^{-1/2}$, recovering
$u$. The gaps grow without bound, so two different translates cannot
agree eventually. This recovers $a$ too. Cut zero alone has all
digits zero.

\subsection*{Slow drift}
Take
\[
  T(x)=x\theta(x),\qquad
  \theta(x)=14.5+\tfrac12\sin(\log\log(x+20)).
\]
Since $|x\theta'(x)|\le 1/(2\log20)<0.17$, the required slope
bounds hold. We have $M(x)=\theta(x)+O(1/x)$ and
$\theta(P(x))-\theta(x)=O(1/\log x)$ as $9x\le P(x)\le31x$.
The arguments $\log\log(n_j+20)$ increase without bound in steps
tending to zero. They approach every angle modulo $2\pi$ along
subsequences, by taking the first crossing of successive translates
of that angle. This proves Theorem C.\hfill$\square$

\section{A binary word with exact rows at almost all heights}

We now prove Theorem A. There are two difficulties. To make the mean
drop, a new row must have exactly the length specified by the prefix
already written. To exclude cubes, it is insufficient to check each
row separately. We first give the two devices that handle the joins.
All finite data for them are in the appendix.

\subsection*{Words stable under expansion}
A word has period $p$ if letters at distance $p$ agree wherever both
are present. Say a binary word is in $G$ if it has no factor of period
$p$ and length
\[
        L(1)=3,\quad L(2)=5,\quad L(3)=9,\qquad
        L(p)=3p-5\quad(p\ge4).
\]
In particular it is cube-free and has no alternating five. Below,
only in the coding, digits $0,1$ denote the letters $1,2$ respectively.
Write $E_b$ for expansion starting with digit $b$ and alternating.
The run length at a digit is one plus that digit.

\begin{lemma}\label{preserve}
Both expansions preserve $G$. In particular $\K$ belongs to $G$.
\end{lemma}
\begin{proof}
Runs in an expansion have length one or two. An alternating five
would give three complete singletons. A cube of period three must
have cyclic runs of lengths one and two alternating, exposing at
least five complete alternating lengths. Both are excluded in the
input.

Suppose a factor has period $p\ge4$ and length $3p-5$.
Its periodic continuation has no triple, since at least $p+2$
letters are visible. Let $q$ be the even number of runs per cyclic
period. If $q=2$, then $p=4$ and seven letters expose three complete
doubles. Otherwise imagine deleting five consecutive letters from
three periods on a circle. Discard the runs meeting the deletion
and any uncertain singletons at the ends. At most seven positions
are lost, since a visible double is complete and at most one extra
letter is lost at each end.

If six or seven runs are lost, at least $q+2$ complete runs remain,
except possibly for $q=4$ with seven losses. Thus the cyclic list
of lengths has no triple. Any six consecutive lengths then total
at least eight, impossible. In the exception the seven lost runs
are singletons, forcing the whole cycle to be singletons, again
impossible. Hence at least $3q-5$ consecutive complete lengths
remain, of period $q$, contrary to the input condition.
Starting with the letter $2$, repeated expansion starting with
letter $1$ gives $11,12,122,\ldots$ and arbitrarily long prefixes
of $\K$.
\end{proof}

On an auxiliary alphabet let $Q$ exclude period $p$ on $3p-1$
symbols for every $p\ge1$. We will use an infinite square-free
word on three symbols. For a short proof of existence, iterate
$0\mapsto01,1\mapsto10$ starting at 0. Its limit has no factor
of period $p$ and length $2p+1$. For even $p$, taking alternate
positions would give the same violation at half the period.
For odd $p$, a double would repeat at opposite parity, impossible
since doubles start only at odd indices. An alternating factor
cannot have odd period here either. The successive distances
between ones are therefore in $\{1,2,3\}$ and form a square-free
word. Two equal lists of consecutive distances would give two equal
blocks followed by their first letter.

\begin{lemma}[Computer-assisted]\label{code}
The blocks $B_0,\ldots,B_{19}$ of length 210 in the appendix
map $Q$ into $G$ by concatenation. A window of length 90 in such a
coding determines its offset modulo 210.
\end{lemma}
\begin{proof}
The pair check in the appendix gives the offset assertion, distinct
prefixes of length 206 and exclusion through $p=47$. These short
factors fit in a pair. For $p\ge48$ the comparison length $2p-5$
exceeds 90, so $p=210k$. If the comparison begins at offset zero,
it contains $2k-1$ complete blocks. At offset $r>0$ the length
after the first partial block is $210(2k-1)+r-5$. For $r=1,\ldots,4$
the last partial match has at least 206 digits, which still identifies
its block. In all cases $2k-1$ consecutive symbols agree at distance
$k$, violating $Q$.
\end{proof}

\subsection*{Starting an arbitrarily long exact stretch}
Let $\wt$ count ones in the digit encoding. Use $S=\{1,4,13,14\}$
as block indices. Given $0\le h\le60$, bits $a,b$ and a residue $z$
modulo 210, the second check in the appendix supplies a template
\[
 U^+=H\,B_{18}\,(\text{middle})\,B_{19}\,T,\qquad
 U=U^+\text{ with its first }h\text{ digits deleted}.
\]
Here $H,T$ are a suffix and a prefix of distinct blocks outside
$S\cup\{18,19\}$, with $|H|\ge\max(h,5)$. The first five digits of $U^+$ are $01011$
or $10100$ according as $a=0$ or $1$. With $q$ the weight of the
deleted header, we have
\begin{equation}\label{res}
                  |H|+|T|-h-q\equiv z\pmod {210}.
\end{equation}
The middle may be any nonempty coded $Q$ word on $S$. The four
outside symbols occur once each and cannot enter a violation of
$Q$, in which every symbol repeats. Thus $U^+$ is in $G$.

Let $V_1=E_b(U)$ and continue expanding each $V_i$ to $V_{i+1}$,
always continuing the alternating colours across the input rows.
\begin{lemma}[Computer-assisted]\label{tail}
The entire concatenation $U^+ V_1 V_2\cdots$ is in $G$.
\end{lemma}
\begin{proof}
The join check gives unique 31-digit factors $m,n$ of $U^+$,
$m$ in its final 65 digits and $n$ strictly inside the first 65 of
$U$. Neither occurs in an expansion of a $G$ word, since the list
of lengths of its internal runs violates $G$. Let $v$ be the image
of $n$ with one actual neighbouring digit on each side. Its length
is at most 64 and it ends within the first 70 digits of $V_1$.
It is absent in $U^+$. None of $m,n,v$ occurs across $U^+|V_1$.
The join is safe through period 70.

Induct on the number $j$ of images appended. The suffix
$V_1\cdots V_j$ is a single expansion of $U V_1\cdots V_{j-1}$.
It belongs to $G$ by induction and Lemma~\ref{preserve}, so lacks
$m,n$. In its input the only $n$ is the one in $U$. Every occurrence
of $v$ in the suffix decodes that $n$ on complete runs, fixing the
padding too. Thus $m,v$ are unique in the concatenation.
A crossing violation of period $p\ge71$ has length at least 208,
so includes the last 65 digits on the left or the first 70 on the
right. It contains $m$ or $v$. But every subword of length at most
$p-5$ in $3p-5$ periodic letters has a copy one period earlier or
later. This contradicts uniqueness.
\end{proof}

The middle can have any sufficiently large number of blocks and a
mean below $3/2$ by a fixed margin. Replace the symbols of the
square-free word by
\[
                         (1,13),\ (1,14),\ (4,13).
\]
The two coordinate alphabets are disjoint. A violation of $Q$ has
even period $2k$ and includes at least $3k-1$ full pairs at period
$k$, hence a square in the source. Cut a prefix to the desired
length. For the three pairs the weights minus 210 are $-5,0,-2$.
The zero case cannot occur twice consecutively. Bounded changes
at the ends do not remove the margin.

\subsection*{The high pieces}
Use pairs whose first block is 14 and whose second block follows
a square-free word on $4,8,9$. We may change the first block of
the first pair to 15. A violation of $Q$ would again have even
period $2k$, and at least $3k-1$ second symbols at period $k$.
Thus the piece is in $G$. All complete blocks have weight at least
106. Every interval has sum at least $(3/2+1/210)$ times its
length, up to bounded end losses.

We can start with either $01011$ or $10100$ by trimming the first
block. We can end after $0011$ or $1100$ by cutting back at most
60 digits from any sufficiently late position, by the short checks
in the appendix. The same cutback is possible near the end of a long
exact row with two preceding exact expansions inside a $G$ piece.
Otherwise the final 60 letters give at least 29 complete runs with
no adjacent doubles. Their lengths, in ordinary letters, give a
factor without $22$ in the preceding row. Its at least 13 interior
runs have length one at alternate places. The intervening interior
lengths must be two to avoid triples. That forces an alternating
five two rows back. This also proves the cutback assertion in $\K$.

\subsection*{Fitting the pieces}
At every external join use two doubles on the left and start the
right piece with the alternating four followed by a repeat, choosing
the first digit opposite the last on the left. Thus the two possible
joins are
\[
                      0011\mid01011,\qquad 1100\mid10100.
\]
We arrange for every join position to exceed four times its predecessor.

Follow $\K$ to a sufficiently late $n_l$. Cut back by at most 60
and start a high piece. The value of $n_l$ does not change since
$n_{l-1}$ precedes the cutback. In a triple-free prefix of length
$x$ the sum is at least $x+\floor{x/3}$. Thus large orbit points
grow by a factor at least $5/4$. Follow the high piece for a fixed
number $B$ of orbit steps, up to $n=n_{l+B}$. Choose $B$ so large
that $n$ exceeds ten times the preceding join position and the old
prefix costs less than half the high margin, even after bounded end
changes. This is possible since $n_l/n\le(5/4)^{-B}$.

Cut back $h\le60$ digits from $n$. Let $F$ be the sum in ordinary
letters through cut $n-h$. Take the template with the required first
digit $a$, with $b=n\bmod2$ and
\[
                           z=F+h-n\pmod {210}.
\]
The header of $U^+$ gives $P(n)=F+h+q$. By \eqref{res}, $|U|$
has residue $F+h+q-n$, so we can make it exactly $P(n)-n$ by
choosing the number of middle blocks. This number is large since
$P(n)-n\ge\floor{n/3}$. The preceding orbit point again precedes
the change. Hence $U$ fills precisely $[n,P(n))$, and
Lemma~\ref{tail} supplies as many exact expansions as desired.
The prefix at $n$ has mean above $3/2$ by a fixed margin and $U$
has mean below $3/2$ by a fixed margin. Equation~\eqref{fall}
gives a fixed positive drop.

Repeat, leaving successively longer exact stretches, enough also for
the fourfold join spacing. Only a bounded number of heights per high
piece can be affected, including both cutbacks. For any $R$, beyond
a fixed initial segment these clusters are separated by at least $R$
heights. Their number in $r$ consecutive heights is at most
$O_R(1)+r/R$. This gives uniform density zero.

\subsection*{No cube at the joins}
Exactly one alternating five starts at each join, on the last digit
of the left piece. There is no alternating six or triple. A crossing
cube of period three either contains the first four alternating
digits on the right or contains the last four digits on the left.
Neither four has period three. Small cubes cannot meet two joins.

Let a cube have period $p\ge4$. If it contains an alternating five,
the first such start has offset $r<p$ in the cube, since otherwise
it repeats earlier. Its translate by $p$ also fits. If $r\le p-5$,
a third fits, contradicting the spacing. Otherwise $p\le r+4$.
The first absolute start is at least $r$, so the second is too
close to it, since the first join was chosen late. Without a full
alternating five the cube can use at most three digits beyond the
first join it crosses. That leaves at least $3p-3$ letters of period
$p$ in a $G$ piece, impossible.

\subsection*{Isolated twos}
Work in ordinary letters. Between consecutive singleton $2$'s,
two successive double $2$-runs must have just one intervening $1$
since $1221122$ has period four. Three such double runs would give
$122122122$. In each case the preceding $1$ is available. Thus
there are at most $2+2+1+2+2=9$ intervening letters. At a join the
next singleton $2$ is the second or first new site respectively.
The double runs in the preceding gap and their preceding $1$'s are
on the left, so the same bound holds. The first singleton $2$ in
$\K$ is the sixth letter. This proves the ten-site assertion, with
isolation tested in the ambient word.

\subsection*{Counting the errors by sites}
Take a full row strictly inside a high piece with its entire image
also inside that piece. We may increase $B$ to ensure such rows.
Consecutive first blocks $B_{14}$ in the pairs start 420 sites apart.
Their images start $420+107+106=633$ sites apart. If both blocks
expanded correctly, their images would agree because the input
starts have the same parity. Their first 90 digits would therefore
occur at offsets differing by $3$ modulo 210, against
Lemma~\ref{code}. Pair the first blocks disjointly. This gives at
least one wrong parent per 840 sites up to bounded end losses.
The row occupies a fixed positive fraction of the prefix ending
with it, by triple avoidance. This proves Theorem A.\hfill$\square$

\section{What survives in each example}

Use $q=4$ for B and $q=2$ otherwise. Exactness refers to the
prescribed rule in the respective construction. In A we require
the first twenty letters of $\K$ even if a shorter prefix was
requested. A letter move at depth $h$ must take every actual
$h$-digit column immediately before that letter to the next
$h$-digit column. In the table Yes and No are proved, for A with the
computer checks of the appendix, and a question
mark means unknown here. Square period means the length of the
repeated block. Complexity counts the distinct factors of length $n$.

\begin{table}[ht]
\caption{Which properties of $K$ survive?}\label{tab}
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Property & A & B & C & D\\
\midrule
Alphabet $\{1,2\}$ and initial $122$ & Yes & No & No & No\\
Literal self-reading & No & Yes & Yes & Yes\\
Whole rows exact at density one in height & Yes & Yes & Yes & Yes\\
Wrong parents have density zero & No & Yes & Yes & Yes\\
Self-reading with a cyclic order of all letters & No & Yes & No & No\\
Such an order with sum coprime to its size & No & No & No & No\\
Colour from parent and index digit alone, exactly & No & Yes & No & Yes\\
Letter moves on every finite column, transitive & No & Yes & No & Yes\\
Prefix fall identity \eqref{fall} & Yes & Yes & Yes & Yes\\
Every ten sites contain an isolated $2$ & Yes & No & No & No\\
No cube & Yes & No & No & No\\
All square periods at most $27$ & No & ? & No & No\\
No marked square & ? & ? & Yes & Yes\\
Equal columns at distance at least $16$ & ? & ? & Yes & No\\
Polynomial factor complexity & Yes & Yes & ? & Yes\\
\bottomrule
\end{tabular}
\end{table}

Here are details for the less immediate entries. In A a self-reader
starting with $1$ would be exact everywhere, since binary maximal
runs alternate. Consider the first hundred parents of the row
immediately before the low row. Their children begin at the start of
the low row, and their letters form a word in $G$. If all singletons have the correct
colour and every double is monochrome, each string of doubles is
forced by a neighbouring singleton in those hundred positions.
Indeed no three input letters are $2$, and two monochrome images
meeting with at least one double must differ by triple avoidance.
The first 65 digits of $U$ would be part of an expansion of a
$G$ word, contrary to the marker $n$ of Lemma~\ref{tail}.

Thus a singleton changes colour or a double splits. Exactly one child
then changes, toggling the predicted parity of
$P^2(i+1)-P^2(i)$ at that parent $i$. Suppose the letters acted
on three-digit columns by some permutations. The first two digits of
the image depend only on the letter and the first two digits. Since the
action is one-to-one, the change of the third digit then also depends
only on these. In the initial prefix all four strings of the first two
digits already occur before $1$ at cuts $0,3,6,9$ and before
$2$ at $1,2,7,8$, with their correct images. This also precludes
exact colours determined by the letter and index bit.

For C take the sine target and the stated low choice in case of a
tie. In $R(1)$ all nine lengths are 9. The low choice gives total
colour 93 before repair, so $S(9)$ would be odd, whereas $b_2=0$.
Run 6 is changed to $31$. Cuts 1 and 5 have the same first three bits
$1,1,1$ and the same following letter $9$, yet the sums of their
children, $108$ and $279$, differ in parity. So the next three-bit
columns differ. Runs 2 and 6 also have the same parent letter and index
parity but different colours. Also $S(9)=9\cdot112<13.8\cdot81$.
Runs 10 through 18 have length 12 and the high choice without
repair, giving $(31^{12}\,9^{12})^4$, a square of period 48.
In A the block $B_{18}$ occurs in every low row. Its digits at
positions $121$ to $176$, counted from $0$, form a square of period $28$.
In D the run of 99 copies of $11$ suffices to disprove the bound 27.
In C distinct columns preclude marked squares. In D cuts 0 and 2
have equal columns.

For $\K$, B and D the maximum letter is bounded and every sufficiently
long factor has mean at least $1+\eps$ for some $\eps>0$. Indeed the
lengths of runs of $1$ are bounded. A factor of length $n$ is
specified by a parent factor of length $\le n/(1+\eps)+O(1)$,
the initial residue and an offset bounded by the largest letter.
Extend the parent factor to a common upper length on the right.
The complexity $p(n)$ thus satisfies $p(n)\le C p(\lceil\alpha n\rceil)$
for large $n$ and some $\alpha<1$, proving a polynomial bound.

\subsection*{Complexity of A}
Use the ternary word of successive distances constructed in
Section~5 for both the high and low pieces. The binary fixed point
used there has $O(n)$ factors of length $n$. Indeed take the least
power of two at least $n$. A factor fits inside the images of two
letters at this scale and there are only linearly many offsets.
A distance factor of length $n$ is read in $3n+1$ bits, so has the
same bound on its count. The two fixed length codings preserve this
bound. The exterior blocks and trims have bounded length.
There are only $O(1)$ choices of their contribution at either end
of a factor, leaving a factor of the fixed coding. This gives a
linear bound over all high pieces and low rows together.

Partition the word into the initial segment, high pieces, headers
of length at most 60, low rows and individual exact images, the last
possibly cut short. Let $p_*(n)$ count factors lying in one part,
over all parts together. For a factor in an image the shortest
covering parent interval has length at most
$m=\lceil3n/4\rceil+4$, by the absence of triples. If its parent
row has length less than $2m$, it starts at $O(n)$, because a row
at $x$ has length at least $\floor{x/3}$. Its image also lies
within the first $O(n)$ sites. Otherwise we can extend the covering
interval on one side to length $m$. The factor is specified by
that parent word, the initial parity, the side chosen and a trim
of at most one letter at the unextended end. Hence
\[
                        p_*(n)\le O(n)+8p_*(m)
\]
for large $n$, giving a polynomial bound. Outside the first $O(n)$
sites all parts other than headers have length at least $n$, by
row growth and the spacing of joins. A remaining factor uses at most
two such parts and one bounded header. Summing over the split lengths
preserves a polynomial bound.

\subsection*{Scope}
For the corresponding facts on $\K$, the bound 27 is the
Carpi--Lepist\"o square classification as reported by Sing
\cite[\S5]{Sing}. The marked square exclusion and the computer-assisted
spacing 16 are \cite[Theorems 1 and 2]{marked}. The isolated-$2$
argument applies directly by Lemma~\ref{preserve}.

None of the examples combines the alphabet $\bb$, the initial
letter $1$ and literal self-reading. Already literal self-reading
with a cyclic order of coprime sum and size is absent from this
list. The distinctions matter in two different steps of a possible argument.

First, excluding infinitely many drops of a fixed size using only a prescribed start, polynomial
complexity, cube avoidance and a negligible proportion of exceptional
heights would contradict A. Even after such drops have been excluded,
one still has to explain why small changes do not accumulate.
C shows that self-reading and distinct columns alone do not explain
this. Its conclusion concerns the mean of the letters. Over a larger
alphabet that mean does not specify all letter frequencies.

Second, transitivity allows a path to a prescribed column. For
occurrence, that path must be read along the word, with the right
neighbouring letters. B separates these two statements even for a
cyclic order. D shows that excluding marked squares does not bridge
the gap when the colour can also depend on the parent. No one
additional hypothesis is thereby proved necessary in every argument.

\appendix
\section{Finite data for the binary construction}\label{app}

The following is a specification for reproducing the finite part
of Theorem A. All positions and block indices start at zero.
Read each line in hexadecimal, most significant bit first, as exactly
210 digits, padding on the left with zeros. Line zero gives $B_0$.
{\small
\begin{verbatim}
1349b2d934b26936969b4b269364b4b64d2d364b4b64b64d92d36
259364b4b26d26cb4b2696cb4d92c9b49a5b2d2c9a59364b26936
25a6d2d969b49a592d2d969b25934b26d364b65a59349b4b26936
25936934b26964b4b65a4d2c9b4d96934b26d365b26d365b25936
12d969b49b4b64d2c96cb4da5a4d92d36934b4da4da6cb49a5936
134b4da5a6d2696934b2696cb49b4d96c964da6cb49b49a592d36
2592d969b25a6d26964d96934b49a592d364d26cb49a593696936
12c9a4d969b26d364b65a592d92d36964d2c9b4b49a5a6c9b2d36
16c9b4b25a6c9a4d934b25b25a4da5b2d365b26d26cb4b25b2d36
16c9b2d92d9365a592d969b4b65a4d2c9a592d9349b25b2d36936
16c9b25a6d2d96964d934b4da59349b26964d96c964da6c9a5936
16c9a59349b49a5934b4da4d2d934b4da592d96964b49a5b25936
2592d96934b64b26964d9349b2d92c9a5a4d2c9b2d365a5b26936
2592d364b49a592d92d2696934b64d26c964da592d969b4b26936
12c9b4b49b4b26d26d365b26d26d364da6c9b2d934b49b2d92d36
16c9b2d92d364b26d365b269365a4da4d2d2696c969b4b25b2d36
16964d2d9369b2d9349b2d365a59349b49a5a6d26d2d365b26936
2592d969b49a592d369369b259349b2d9364b49a592d365b26936
1349b2d364d2c969b49a5b25b26c96964d26d364d26d364b26936
134b26d365a4d2d969b49b4b26d364d2c9a5a4d2c96c9b2d92d36
\end{verbatim}
}
\subsection*{Pair check}
For each of the $20^2$ ordered pairs, including equal pairs, form
the 420-digit string. At every start at which $L(p)$ digits fit,
compare the first $L(p)-p$ digits with those $p$ farther on,
for $1\le p\le47$. No comparison is equal. For $p=2$ this also
tests constant fives, already covered by triples. Store each 90-digit
word starting at positions 0 through 209 with its position.
There are $21\,780$ different words and no conflicting positions.
The twenty prefixes of length 206 are distinct. The weights in order are
\[
\begin{gathered}
104,\ 103,\ 105,\ 105,\ 106,\ 105,\ 103,\ 105,\ 106,\ 106,\\
105,\ 103,\ 103,\ 102,\ 107,\ 106,\ 106,\ 104,\ 103,\ 105 .
\end{gathered}
\]
Block 14 contains $01011$ and block 15 contains $10100$.
For blocks $4,8,9,14,15,16$, in each ordered pair mark the ends
of $0011$ and $1100$. Every cut in the second block has a marked
end at most 60 digits back, allowing the cut itself. For this
short check one may use the hexadecimal strings directly, testing
four consecutive bits at a time.

\subsection*{Join check}
We give the search with the head and tail tests separated so that
the middle never has to be generated. In this description
$A[i:j]$ denotes the substring at positions $i,\ldots,j-1$.
Call a 31-digit word obstructed if, after discarding its first
and last runs, its list of run lengths fails $G$. Use ordinary
lengths for this test. Make a pool of the strings
\[
        B_{18}B_s,\quad B_sB_t,\quad B_sB_{19},\qquad s,t\in S.
\]
Call a string clean if absent from every pool member. For both
outside indices use the set $\{0,\ldots,17\}\setminus S$.

\begin{enumerate}
\item For each outside $j$ and $1\le r\le210$, set
$D=B_{19}B_j[0:r]$. Try the 31-digit words $m$ ending $d$
digits before the end of $D$, for $0\le d\le34$.
Keep a tail $(j,r,D,m)$ if $m$ is clean, obstructed and occurs
exactly once in $D$.
\item For each outside $i$ and $5\le l\le210$, put
$F=B_i[210-l:210]B_{18}$. Require the indicated starting five
for $a$. Take $0\le h\le\min(l,60)$ and $b=0,1$.
Set $A=F[h:|F|]$, $E=E_b(A)$. For $k=1,\ldots,33$ use
$n=A[k:k+31]$. Require that $n$ be clean, obstructed and unique
in $F$. With $u=k+\wt(A[0:k])$ and $w=31+\wt(n)$, put
\[
                     v=E[u-1:u+w+1].
\]
Require $u+w+1\le70$, $|v|\le64$, $v$ clean and absent from
$F$. Keep the head $(i,l,F,E,n,v)$ for $(h,a,b)$.
\item For each such head try tails with $j\ne i$. Reject if $m$
occurs in $F$, or $n$ or $v$ in $D$. Reject if any of $m,n,v$
occurs across $D|E$, testing all nonempty splits. Check the same
join for periods $p=1,\ldots,70$ at length $L(p)$, using the
last 210 digits of $D$ and first 210 of $E$. In this 420-digit
string test starts $211-L(p)$ through 209 inclusive.
If none fails, mark
\[
             (h,a,b,(l+r-h-\wt(F[0:h]))\bmod210).
\]
\end{enumerate}
The result is all $61\cdot2\cdot2\cdot210=51\,240$ tuples.
It suffices to keep the first successful $m$ for each $(j,r)$,
the first successful $k$ for each head and one witness per tuple.
For instance $(h,a,b,z)=(0,0,0,25)$ has
$(i,l,k,j,r,d)=(0,15,4,2,10,0)$.

These tests cover every permitted middle. A marker has fewer than
210 digits, so cannot cross two boundaries separated by a whole
block. Its possible locations are exhausted by the two ends, the
pool and the join. Deleting the header leaves the intended $n$
strictly internal. Both the part of the input needed for the first
210 output digits and the last 210 input digits are fixed by the
ends. Thus the short crossing tests are independent of the middle.

\section*{Availability and use of AI}

\emph{Availability.} The four constructions date from
27 December 2026. This paper is their first full account. Their formal
proof, described below, has been public since 30 December. The earlier
work that they build on is in the author's own public repository
\begin{center}\url{https://github.com/paglijoh-code/kolakoski-results}\end{center}
The earlier comparison examples
\cite{control,barrier,model,means} first appeared there on
20 December (\texttt{28aa176}, \texttt{6ed6bbc}), 24 December
(\texttt{5d0a997}) and 26 December (\texttt{58b9a6b}), respectively.
The constant-bias construction in \cite{barrier} was added on
22 December (\texttt{4b41154}). The present text gives the finite
inputs in Appendix~\ref{app} and includes an argument at all depths
for the action in D, previously tested only to depth 16.

\emph{Use of AI and checks.} The constructions were discovered with
AI research tools directed by the author. The text was written mainly
by AI tools. AI referees checked the four examples. One of them
read the whole text without seeing earlier reports, rebuilt every
proof and reran the finite checks with programs of its own. The join search had a separate witness check.
No person has checked
the proofs line by line, and there has been no journal peer review.

\emph{Formal proof.} Theorems A to D have a proof in Lean~4, also written
with AI tools, except for the sentence of Theorem A on polynomial factor
complexity. It is in the author's package
\begin{center}\url{https://github.com/paglijoh-code/imitations-palomar}\end{center}
first made public at commit \texttt{4729664}, which has been built in full
on a clean machine. The proof is checked by Lean's kernel and uses only Lean's three
standard axioms (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}). For Theorem A the formal proof is shorter than the one
given here: it needs ten blocks and one join, and does not use the finite
checks of Appendix~\ref{app}. The lemmas of that part of the paper are
therefore not proved formally in the form stated here. Nor are the remarks
outside the theorems and the comparison table.

\emph{Reading.} The author has read the abstract and the introduction, and
relies on the formal proof and on the AI referees for the rest.
The author's ORCID is \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.

\end{document}